\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.6cm,centering,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,linktoc=all,hyperfootnotes=false]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAff}{\mathbb A}
\newcommand{\OO}{\mathcal O}

\newcommand{\cU}{\mathcal U}

\newcommand{\bS}{\mathbb S}

\hypersetup{pdftitle={The Bourgain--Rudnick cap bound from Vojta's height inequality}}
\title{\bfseries The Bourgain--Rudnick cap bound\\from Vojta's height inequality}
\begin{document}
\maketitle
\begingroup
\renewcommand\thefootnote{}
\endgroup
\begin{abstract}
We prove the spherical cap conjecture of Bourgain and Rudnick
\cite[Section~2.2]{BR} using the rational-point case of OpenAI's
Theorem~A \cite{OAI} with empty boundary. Uniformly in both centers,
a ball of radius $r$ meets a sphere of radius $R\ge1$ in at most
$O_\eps(R^\eps(1+r^2/R))$ integer points. For a rational sphere center
of denominator $d$ we obtain $O_\eps((1+r)^\eps(1+r^2/(Rd)))$.
We also treat arbitrary fixed full-rank lattices. The proof uses a
single projective point to encode several equal-length vectors.
Repulsion from the diagonal forces sufficiently small caps onto
curves of bounded degree.
\end{abstract}
\tableofcontents

\section{Introduction}
\subsection{Background and motivation}

The frequencies of an eigenfunction of the flat three-dimensional torus lie
on a sphere. Restriction estimates for such eigenfunctions led Bourgain
and Rudnick \cite{BR} to study the largest number of lattice points in a
single spherical cap. For $R\ge1$ and $r>0$ write
$$
 F_3(R,r)=\sup_{w\in R\bS^2}
 \#\{m\in\Z^3:|m|=R,\ |m-w|\le r\}.
$$
In the range $r=o(R)$ they record the following estimates in
\cite[Section~2.2, p.~885]{BR}.
$$
 F_3(R,r)\lesssim_\eps R^\eps(1+r^2/R^{1/2}),\quad
 F_3(R,r)\lesssim_{\eps,\theta}R^\eps(1+r(r/R)^\theta),
 \quad 0<\theta<1/15 .
$$
Immediately after their equation (2.5) they conjectured the upper bound
$R^\eps(1+r^2/R)$ up to a constant for $r<R^{1-\delta}$ with $\delta>0$ fixed.
For squarefree $n=R^2\equiv3\pmod8$, Humphries and Radziwi\l\l\
\cite{HR} obtained small-scale equidistribution for balls of normalized
area at least $n^{-\theta}$, $0<\theta<1/12$. In the discussion of the
cap conjecture they also give the counting bound
$$
 n^{1/2+\eps}u^2+n^{5/12+\eps}u^{1-\eps}
$$
up to a constant, for normalized radius $u=r/R\lesssim1$.
Under the generalized Lindel\"of hypothesis they indicate that $5/12$
can be replaced by $1/4$. At $r=\sqrt R$ we have $u=n^{-1/4}$, so
the latter bound gives the conjectured exponent on these shells.

The square-root scale is decisive. A covering by caps at that scale
gives the larger radii, and monotonicity gives the smaller ones.
The conjecture concerns the maximum over all centers, so a bound for
average cap counts alone would leave a gap. An application of the conjectured upper bound to
nodal intersections of arithmetic random waves with straight segments
on the three-torus was given by Maffucci \cite{Maf}.

Our argument is related to McKinnon's repulsion principle \cite{McK}.
The negative canonical class of the quadric surface makes it important
to choose a compactification adapted to the equal-length constraint.
We use one projective space for the entire tuple. The canonical class
of the resulting complete intersection and the codimension of its
diagonal give the two exponents that lead to the square-root scale.
For a rational form and center the tuple represents a rational point
even when the radius is irrational. Thus we need only the rational-point case
of OpenAI's height inequality \cite[Theorem~A]{OAI}, with empty boundary.
We state this input in Section~\ref{height}. Zhang and Zhang
\cite{ZZ} used the empty-boundary inequality in a different lattice
problem, to control additive relations among points on a circle
in their work on eigenfunctions of the two-torus.

\subsection{Main results}

Write $B(w,r)$ for a closed Euclidean ball. Our main result includes
the conjecture with no restriction on the location of the cap or on the
arithmetic of the radius.

\begin{theorem}\label{main}
For every $\eps>0$, $R\ge1$ and $r>0$,
\begin{equation}\label{br}
 F_3(R,r)\lesssim_\eps R^\eps\left(1+\frac{r^2}{R}\right).
\end{equation}
In particular $F_3(R,\sqrt R)\lesssim_\eps R^\eps$.
\end{theorem}

There is a stronger estimate in which the small power depends only
on the local radius. It also detects the denominator of the sphere
center. For a fixed real symmetric positive definite matrix $A$ of
size three, define
$$
 N_A(c,w;R,r)=\#\{x\in\Z^3:(x-c)^{\mathsf T}A(x-c)=R^2,\ |x-w|\le r\}.
$$
We call $A$ projectively rational if it is a real scalar multiple of a
rational matrix. For $c\in\Q^3$, write $d(c)=\min\{d\in\Z_{>0}:dc\in\Z^3\}$.

\begin{theorem}\label{real}
Let $A$ be as above. For every $\eps>0$, $R\ge1$, $r>0$ and $c,w\in\R^3$
the following estimates hold.
\begin{enumerate}
\item If $A$ is projectively rational and $c\in\Q^3$, then
\begin{equation}\label{ell}
 N_A(c,w;R,r)\lesssim_{A,\eps}(1+r)^\eps
 \left(1+\frac{r^2}{R\,d(c)}\right).
\end{equation}
\item If $A$ is not projectively rational or $c\notin\Q^3$, then
\begin{equation}\label{irr}
 N_A(c,w;R,r)\lesssim_\eps(1+r)^\eps.
\end{equation}
The constant in \eqref{irr} is independent of $A$.
\end{enumerate}
\end{theorem}

For example, on a sphere centered at a rational point of denominator
at least $R$, the whole sphere contains $O_\eps(R^\eps)$ integer
points. For the unit lattice and center zero, \eqref{ell} gives
\eqref{br} when $r\le2R$, and larger caps are covered by the case $r=2R$.

\begin{corollary}\label{lat}
For any fixed full-rank lattice $\Lambda\subset\R^3$, any translate
$\Lambda+b$ and any sphere of radius $R\ge1$,
$$
 \#\left((\Lambda+b)\cap(c+R\bS^2)\cap B(w,r)\right)
 \lesssim_{\Lambda,\eps} R^\eps(1+r^2/R).
$$
\end{corollary}
\begin{proof}
For $r\ge2R$ we may recenter the ball at a point of the sphere and
take radius $2R$. Write $\Lambda=M\Z^3$. Pull back by $x\mapsto M^{-1}(x-b)$
and apply Theorem~\ref{real} with $A=M^{\mathsf T}M$ and local radius $\|M^{-1}\|r$.
\end{proof}

The denominator in \eqref{ell} has a direct consequence for lattice
points in a single residue class. For comparison, Ellenberg, Michel
and Venkatesh \cite{EMV} studied asymptotic distribution over residue
classes on squarefree shells. The following upper bound holds in every
class, with no coprimality restriction on the modulus.

\begin{corollary}\label{congruence}
Let $a\in\Z^3$, $q\ge1$ be an integer and $g=\gcd(a_1,a_2,a_3,q)$.
Uniformly for $R\ge1$, $r>0$ and $w\in\R^3$,
\begin{equation}\label{residue}
 \#\{x\in\Z^3:|x|=R,\ |x-w|\le r,\ x\equiv a\pmod q\}
 \lesssim_\eps (1+r/q)^\eps\left(1+\frac{gr^2}{Rq^2}\right).
\end{equation}
In particular a primitive class modulo $q$ contains at most
$O_\eps(R^\eps(1+R/q^2))$ points of the entire sphere.
\end{corollary}
\begin{proof}
If $q\le R$, write $x=a+qm$ and apply \eqref{ell} to the sphere of
radius $R/q$ with center $-a/q$, which has denominator $q/g$.
If $q>R$, the rescaled sphere lies in a ball of radius one, which
contains a bounded number of integer points. The last assertion follows
by taking $g=1$, $w=0$ and $r=R$.
\end{proof}

We explain the exponents in \eqref{br}. For a rational positive
definite form $Q$ and $k$ equal-norm vectors, the projective complete
intersection $X_k$ defined by $Q(x_i)=Q(x_1)$ has canonical class
$-(k+2)H$. The diagonal has codimension $2k-2$, so blowing it up
contributes $2k-3$ times the exceptional divisor. For a nonconstant tuple of integer points
in a cap of radius $r$, the projective height of the tuple of differences
from its first entry is at most $\log(2r)$.
For points in a cap of radius $R^{1/2-\delta}$ this yields a gain
with coefficient
$$
 (2k-3)(1/2+\delta)-(k+2)=(2k-3)\delta-7/2 .
$$
We may choose $k$ after fixing $\delta$. The exceptional set in the
height inequality then gives a bounded-degree equation cutting the
sphere properly. The use of a single projective space is essential to
this calculation. Separate projectivization of the blocks loses the
linear system of their differences.

The uniform estimate for the resulting curves is a special case of
Barreto and Price
\cite[Corollary~1.4 and Lemma~2.3]{BP}. Their affine concentration theorem
is uniform in the coefficients. For a smooth quadric surface with a smooth
hyperplane section at infinity the logarithmic canonical class is $-H$,
so the ambient estimate from that theorem still has a positive exponent.
On a curve without real points at infinity the corresponding exponent
is zero. We include the curve argument to specify precisely the inputs
and uniformity needed here.

\subsection{Organization}

Section~\ref{height} records the height inequality and analyzes the
equal-norm varieties. Section~\ref{sec:descent} proves the bounded-degree
reduction. Section~\ref{curves} proves the uniform curve estimate by
specializing the fiber-power method of \cite{BP}. Section~\ref{finish}
passes to real quadratic forms and recovers the critical radius.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item The norms $|\cdot|$ and $|\cdot|_\infty$ are the Euclidean and
maximum norms. The letter $H$ denotes the hyperplane class on the
projective space under consideration or its indicated pullback.
\item We write $U\lesssim_{\alpha} V$ if $U\le C_\alpha V$, and
$U\sim_\alpha V$ for the corresponding two-sided comparison.
All constants are independent of the centers and scale parameters
unless a dependence is indicated.
\item All heights are logarithmic. For line bundles we use additive
notation and write $\equiv_{\rm lin}$ for linear equivalence.
The degree of an affine curve is the degree of its projective closure.
\end{itemize}

\section{The height inequality and the equal-norm varieties}\label{height}
\subsection{The arithmetic input}

We use the following special case of \cite[Theorem~A]{OAI}. In its
notation take the ground field to be $\Q$, the degree bound to be one
and the boundary divisor to be empty. The discriminant and counting
terms then both vanish.

\begin{theorem}[OpenAI]\label{vojta}
Let $Y$ be a smooth projective geometrically integral variety over $\Q$
and let $L$ be a big line bundle on $Y$. For every rational $\eta>0$
there are a proper closed subset $Z\subsetneq Y$ and a constant $C$
such that
\begin{equation}\label{V}
 h_{K_Y}(P)\le\eta h_L(P)+C,\quad P\in Y(\Q)\setminus Z .
\end{equation}
\end{theorem}

We use $\eta=1$ in both applications, with $Y$ and $L$ fixed before
varying the points.
For a projective point represented by a primitive integer vector $z$,
$h([z])=\log|z|_\infty$. We use additivity, functoriality and the bounded
ambiguity of Weil heights as in \cite{HS}. We recall two consequences.
If $D$ is effective, $h_D$ is bounded below off its support. If
a rational point off $D$ reduces into $D$ at a good prime $p$, then
\begin{equation}\label{hit}
 h_D(P)\ge\log p-O(1).
\end{equation}
Indeed choose a very ample bundle $M$ such that $M-D$ is globally
generated. In the complete embedding by $M$, generators of $M-D$
multiplied by the section of $D$ are given by integral linear forms
after clearing fixed denominators. They do not all vanish at $P$.
Applied to primitive coordinates they are all divisible by $p$ in
the second situation, outside a fixed finite set of primes. Comparing
the heights for $M$ and $M-D$ gives both assertions.

\subsection{A common projective space}

Fix a positive definite ternary quadratic form $Q$ over $\Q$. For $k\ge1$
let $X_k\subset\PP^{3k-1}$ be given in blocks of three by
\begin{equation}\label{X}
 Q(x_i)=Q(x_1),\quad 2\le i\le k .
\end{equation}
The blocks have a single common scale. We write $V_k$ for the affine cone
and $\Delta_k$ for the projective plane $x_1=\cdots=x_k$.

\begin{lemma}\label{model}
The variety $X_k$ is geometrically integral, normal and of dimension $2k$,
with $K_{X_k}\equiv_{\rm lin}-(k+2)H$. The diagonal $\Delta_k$ is in
the smooth locus. There is a projective resolution
$\sigma:\widetilde X_k\to X_k$ over $\Q$, an isomorphism on the smooth
locus, such that
$$
 K_{\widetilde X_k}\equiv_{\rm lin}\sigma^*K_{X_k}+G_k
$$
with $G_k$ effective and supported over the singular locus.
\end{lemma}
\begin{proof}
For $k=1$ the assertions are immediate. For $k\ge2$ the affine variety
$V_k$ fibers over the common value of $Q$.
Away from zero the geometric fibers are products of smooth integral
quadrics of dimension two. The zero fiber is a product of integral
quadric cones of the same dimension. Since there are $k-1$ equations
in $3k$ variables, no component can lie over zero. Equivalently the same
dimension argument excludes components over any single value.
The geometric generic fiber is integral. Thus the equations define a
generically reduced complete intersection with a single component,
hence a geometrically integral scheme. Its dimension is $2k+1$.
Adjunction gives
$$
 K_{X_k}\equiv_{\rm lin}(-3k+2(k-1))H=-(k+2)H .
$$

The Jacobian drops rank exactly when at least two blocks vanish.
For instance, using the common value as an extra variable, a row relation
has coefficients summing to zero and supported on the zero blocks.
The locus with exactly $2\le s<k$ zero blocks has projective dimension
$2(k-s)-1$, hence codimension $2s+1$. Normality follows from the
complete intersection property and regularity in codimension one.
The diagonal has no zero block.

We give the resolution calculation since the discrepancy sign will
matter. For a proper subset $I\subset\{1,\ldots,k\}$ with $|I|\ge2$,
let $Z_I$ be the locus where all blocks in $I$ vanish. Blow up their
strict transforms in decreasing order of $|I|$, taking any order for
equal sizes. Near a geometric point with precisely $s$ zero blocks the
local model in the \'etale topology is
$$
 \AAff^{2(k-s)-1}\times V_s
$$
near the vertex in the second factor. Indeed, in each nonzero block
one can use $Q$ as one of three local parameters. On projectivizing,
one coordinate along the common scaling direction is removed. More
explicitly, use an affine chart fixing one nonzero coordinate in a
nonzero block. The common value at the point is zero, so the derivative
of $Q$ on this block remains nonzero on the chart by Euler's identity.
Eliminating the common value by one zero block leaves precisely the
equations of $V_s$. The centers through the point correspond to
subsets of its zero blocks.

The first blowup there is the blowup of the vertex of $V_s$.
It is the total space of $\OO_{X_s}(-1)$, as is also seen in the
ordinary blowup charts by dividing the quadrics by the square of the
exceptional parameter. The relative canonical coefficient is
$$
 3s-1-2(s-1)=s+1.
$$
Here $3s-1$ is the coefficient for the ambient affine blowup and the
$s-1$ strict transforms are obtained from equations of order two.
They remain a complete intersection by the description of the total space.
The remaining centers in this chart are the inverse images of the
corresponding centers on $X_s$ under the line bundle projection.
Blowup commutes with this smooth base change and relative canonical
divisors pull back under it. Induction starting at the smooth varieties
$X_1$ and $X_2$ proves that the final space is smooth and that the
accumulated discrepancy is effective. All centers are defined over
$\Q$ and lie over the singular locus.
\end{proof}

\section{Repulsion on the equal-norm variety}\label{sec:descent}
\subsection{A height for the diagonal}

Let $k\ge3$. Blow up $\widetilde X_k$ along $\Delta_k$, which is
unchanged by the resolution of Lemma~\ref{model}. Write $Y_k$ for the
result, $E$ for the exceptional divisor and $\pi:Y_k\to X_k$ for the
composite morphism. We use $H$ for $\pi^*H$ as well. Since the center
is smooth of codimension $2k-2$, we have
\begin{equation}\label{KY}
 K_{Y_k}\equiv_{\rm lin}-(k+2)H+(2k-3)E+G
\end{equation}
where $G$ is effective over the singular locus of $X_k$.
The bundle $H$ is big because the original hyperplane bundle is very
ample and $\pi$ is birational.

The linear forms $x_i-x_1$ for $2\le i\le k$, taken coordinate by
coordinate, generate the ideal of $\Delta_k$ twisted by $H$.
Their pullbacks, after removal of $E$, generate $H-E$ on $Y_k$.
Indeed their common zero scheme on $X_k$ is the diagonal, and the first
resolution is an isomorphism in a neighborhood of it. Thus they define
a morphism to $\PP^{3k-4}$. For a rational point $P$ over a smooth point
$[x_1:\cdots:x_k]$ off the diagonal we obtain
\begin{equation}\label{hE}
 h_E(P)=h_H(P)-h([x_2-x_1:\cdots:x_k-x_1])+O_{Q,k}(1).
\end{equation}

\begin{lemma}\label{geom}
Let $c\in\Q^3$ have least positive common denominator $d$. Suppose that
$m_1,\ldots,m_k\in\Z^3$ are not all equal and satisfy
$$
 Q(m_i-c)=S^2,\quad S\ge1,\quad |m_i-m_1|\le 2r .
$$
The point $[m_1-c:\cdots:m_k-c]$ has a unique lift $P$ to $Y_k$, and
\begin{align}
 h_H(P)&\le \log S+\log d+O_Q(1),\label{upperH}\\
 h_E(P)&\ge \log(S/(2r))+\log d-O_{Q,k}(1).\label{lowerE}
\end{align}
\end{lemma}
\begin{proof}
Every block is nonzero, so the point is smooth and off the center.
Write $g$ for the positive greatest common divisor of all coordinates
of the blocks $d(m_i-c)$, and $b$ for that of all $m_i-m_1$, $i\ge2$.
Minimality of $d$ gives $(g,d)=1$, since a prime dividing both would
divide every coordinate of $dc$. Subtracting blocks gives $g\mid db$,
hence $g\mid b$.
The primitive coordinate formula for the two heights in \eqref{hE} gives
$$
 \begin{aligned}
 h_H(P)&=\log\left(\frac{d\max_i|m_i-c|_\infty}{g}\right),\\
 h_E(P)&=\log\left(\frac{d\max_i|m_i-c|_\infty}
                              {\max_{i\ge2}|m_i-m_1|_\infty}\right)
            +\log(b/g)+O_{Q,k}(1).
 \end{aligned}
$$
Since $\max_i|m_i-c|_\infty\sim_Q S$, both bounds follow.
\end{proof}

The term $\log d$ in \eqref{lowerE} is important. It will allow the
translated problem to be treated without a bound on the denominator.

\subsection{Concentration on a curve}

\begin{proposition}\label{capcurve}
Fix $Q$ as above, $0<\delta<1/2$ and $C_0>0$. There exist
$D$ and $T_0$ depending only on these data with the following property.
Let $c\in\Q^3$, $S\ge1$, $T=S d(c)\ge T_0$, and let $\mathcal M$ be
a set of integer points on $Q(m-c)=S^2$ of diameter at most
$2C_0T^{1/2-\delta}$. There exists a polynomial of degree at most $D$
vanishing on $\mathcal M$ whose restriction to the quadric is nonzero.
The intersection has degree at most $2D$.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{vojta} to $Y_k$ with $L=H$ and $\eta=1$.
For any nonconstant tuple from $\mathcal M$ whose lift lies outside the
exceptional set, \eqref{KY} and the location of $G$ give
$$
 (2k-3)h_E(P)\le(k+3)h_H(P)+O_{Q,k}(1).
$$
Taking $r=C_0T^{1/2-\delta}$ in Lemma~\ref{geom} gives
$$
 h_H(P)\le\log T+O_Q(1),\quad
 h_E(P)\ge(1/2+\delta)\log T-O_{Q,k,C_0}(1).
$$
Consequently
\begin{equation}\label{balance}
 \left((2k-3)\delta-\tfrac92\right)\log T\le O_{Q,k,C_0}(1).
\end{equation}
Choose $k$ so that $(2k-3)\delta>9/2$. The variety and
exceptional set are now fixed. For sufficiently large $T$, all tuples
from $\mathcal M^k$ other than constant tuples have lifts in the
exceptional set. Its image is closed and has dimension below $2k$.
Adjoining $\Delta_k$ therefore gives a fixed proper closed set in $X_k$
containing the projective images of all tuples, including repetitions.

Choose a homogeneous polynomial of degree $D$ vanishing on that closed
set and nonzero on $X_k$. Let $U=\{z\in\AAff^3:Q(z)=1\}$.
The restriction of this polynomial to $U^k$ is nonzero. Indeed every
geometric point of $X_k$ with nonzero common value has a representative
in $U^k$ by a common scaling, and this locus is dense.
Let $V_D$ be the restrictions to $U$ of polynomials of degree at most
$D$ over $\C$. The restriction to $U^k$ belongs to $V_D^{\otimes k}$.
If evaluation of $V_D$ on
$$
 \mathcal T=\{(m-c)/S:m\in\mathcal M\}
$$
were injective, so would be its $k$-fold tensor power, which is evaluation
on $\mathcal T^k$. This contradicts the vanishing just proved. A nonzero
element of the kernel, pulled back by $m\mapsto(m-c)/S$, gives the
desired polynomial. B\'ezout's theorem gives the degree bound.
\end{proof}

\section{Integral points on the resulting curves}\label{curves}
\subsection{The uniform estimate}

\begin{proposition}\label{curve}
For every integer $d\ge1$ and every $\rho>0$ there is $C_{d,\rho}$
with the following property. If $C\subset\PP^3_{\C}$ is an irreducible
curve of degree at most $d$, not contained in the plane at infinity and
with no real point in that plane, then
\begin{equation}\label{curvecount}
 \#\{x\in\Z^3: [1:x]\in C,\ |x|_\infty\le P\}
 \le C_{d,\rho}P^\rho,\quad P\ge2 .
\end{equation}
\end{proposition}

When $C$ is defined over $\Q$, this follows from
\cite[Corollary~1.4 and Lemma~2.3]{BP}. Indeed the normalization has
at least two geometric points over infinity, so its logarithmic
canonical divisor has nonnegative degree. We give a proof for curves
using Theorem~\ref{vojta}. We follow the parameter and common-height
arguments of Barreto and Price \cite[Sections~4--5]{BP} and use the
small diagonal discussed in their introduction \cite[p.~4]{BP}.
For curves this choice works directly. The Cartesian power of
a sufficiently large congruence class cannot be contained in a fixed
proper hypersurface section of the corresponding fiber power.
This is the point where the one-dimensional case simplifies their argument.

\subsection{A family with controlled parameter height}

Suppose the proposition fails. For an unbounded sequence of $P$ there
are curves $C_P$ and sets $\mathcal A_P$ of the indicated points with
$\#\mathcal A_P\ge P^\rho$. We may assume this number exceeds $d^2$.
A homogeneous polynomial of degree $d$ vanishing on the set vanishes
identically on $C_P$, by B\'ezout. Conversely these equations cut out
$C_P$ set-theoretically. To separate any point off the curve, project
to a plane from a center outside the union of the lines joining the
point to the curve. This union has dimension at most two. Pull back
the equation of the image curve and, if necessary, raise the degree
to $d$ by multiplication by linear forms nonzero at the given point.

Let $t_P$ be the space of these degree $d$ equations, viewed as a
Grassmannian point. It is the kernel of the integer matrix of monomial
evaluations on $\mathcal A_P$. In particular $t_P$ is rational and the
reduced curve is defined over $\Q$. Passing to a subsequence makes the
rank constant. The maximal minors of a basis of rows give dual
Pl\"ucker coordinates, so for the Pl\"ucker height
\begin{equation}\label{param}
 h(t_P)\le C_d\log P+O_d(1),\quad C_d=d\binom{d+3}{3}.
\end{equation}
Choose a subsequence with Zariski closure $T$ of the parameters of
minimal dimension, taking an irreducible component containing a
subsequence if needed. The resulting $T$ is geometrically integral
over $\Q$ by density of its rational points. Indeed, in characteristic
zero a smooth rational point rules out several conjugate geometric
components of an integral variety, since that point would lie on all of them. Every fixed proper closed
subset of $T$ contains only finitely many terms of the subsequence.

Consider the incidence family over $T$ cut out by the corresponding
spaces of forms. On a dense smooth open $T^\circ\subset T$ we may use
its reduced structure and assume it is a family of geometrically
integral projective curves. Here are details of the generic assertions.
Fiber dimension and geometric irreducibility are constructible in this
projective family, and the parameters of the sequence are dense.
The reduced dominant component is geometrically reduced at the generic
fiber in characteristic zero. Removing vertical components and shrinking
the base gives geometrically integral fibers by generic flatness and
openness of geometric integrality for flat proper families. The set of
parameters with at least two distinct geometric points at infinity is constructible
by taking the fiber square of the intersection with infinity and
removing its diagonal before projection. It contains all parameters of
the sequence, since complex conjugation pairs the points there without
fixed points. Thus the geometric generic curve has at least two points
at infinity as well.

In a fixed affine parameter chart choose a nonempty principal open
$\cU$ of the affine incidence family on which the morphism to $T^\circ$
is smooth of relative dimension one. We may shrink $T^\circ$ to a
principal open and include its defining condition in that for $\cU$.
Write this condition as $J(t,x)\ne0$, clearing fixed denominators so
that $J$ has integer coefficients. The image of $\cU$ contains a dense
open of the base. Thus $J(t_P,\cdot)$ does not vanish identically on
$C_P$ for all sufficiently late terms, and at most
$d\deg_x J$ of the entries of $\mathcal A_P$ are lost.
The family and these constants are fixed along the subsequence.
In what follows, bounded errors may depend on this family, $d$ and
$\rho$, as well as on the indicated fiber exponent $m$.

\subsection{The common boundary height}

Fix $m\ge3$. Let $U_m$ be the $m$-fold fiber product of $\cU$ over
$T^\circ$. It is smooth and geometrically integral. Indeed its geometric
generic fiber is integral and smoothness over the base precludes
components over proper closed subsets. Take its closure in
$T\times(\PP^3)^m$ and then the closure of the graph of the map
\begin{equation}\label{common}
 (t,x_1,\ldots,x_m)\longmapsto [1:x_1:\cdots:x_m]\in\PP^{3m}.
\end{equation}
Resolve the graph and the inverse image of the hyperplane at infinity
over $\Q$, leaving $U_m$ unchanged \cite{Hir}. This gives a smooth
projective compactification $R_m$ of $U_m$ with morphisms
$f:R_m\to T$ and $g:R_m\to\PP^{3m}$ such that
$D_m=(g^*H_\infty)_{\rm red}$ has simple normal crossings.

The support of $D_m$ consists exactly of the points where at least
one of the $m$ entries is at infinity. In homogeneous coordinates
$[X_{i,0}:X_{i,1}:X_{i,2}:X_{i,3}]$ for the $i$th entry and
$[y_0:(y_{i,j})_{i,j}]$ for the common image, the identities
$y_0 X_{i,j}=X_{i,0}y_{i,j}$ hold everywhere by closure.
If some $X_{i,0}=0$ then $y_0=0$. If all $X_{i,0}\ne0$, the condition
$y_0=0$ would force every $y_{i,j}$ to vanish as well.

Let $A$ be the Pl\"ucker bundle restricted to $T$, and let $s=\dim T$.
The key estimate concerns points $y$ in $U_m$ with parameter $t_P$
and entries from $\mathcal A_P$. Off a fixed proper closed subset,
\begin{equation}\label{canonicalbound}
 h_{K_{R_m}}(y)\ge -(1+(s+1)C_d)\log P-O_m(1).
\end{equation}
In particular the coefficient of $\log P$ is independent of $m$.

To see this, let $C_0$ be the normalization of the geometric
generic curve and let $B_0$ be its reduced inverse image of infinity.
The geometric generic fiber of $R_m$ is smooth and maps birationally
to the product of the original curves. Each dominant coordinate map
lifts to $C_0$ by normality. The resulting map to $C_0^m$ is birational.
The boundary on the geometric generic fiber is still a simple normal
crossings divisor by generic smoothness applied to its strata, and its
support is the inverse image of the coordinate boundary by the graph
identities above. The line bundle $K_{C_0}+B_0$
has a nonzero section because $\#B_0\ge2$, by Riemann--Roch.
The exterior product on $C_0^m$ pulls back to a nonzero logarithmic
top form on the resolved generic fiber. Indeed the poles are at most
simple along the coordinate boundary, and locally the pullback of
$dz/z$ for a boundary coordinate is a sum of logarithmic differentials
and a regular form. It follows that $f_*\OO_{R_m}(K_{R_m}+D_m)$
has positive generic rank. On the generic fiber, using the absolute
canonical bundle instead of the relative one only tensors with a
one-dimensional space from the base.

By Popa and Schnell \cite[Variant~1.6]{PS},
$$
 f_*\OO_{R_m}(K_{R_m}+D_m)\otimes A^{s+1}
$$
is globally generated. In their notation take the exponent one, both
ample bundles equal to $A$, and twist the direct image of
$K_{R_m}+D_m+f^*A$ by $A^s$. The threshold $t$ in that statement is one, the twist exponent is $s$,
and $(R_m,D_m)$ is log canonical. The assertion over $\C$ suffices,
by base change of global sections. For a zero-dimensional base use
the preceding generic-fiber argument alone. By the projection formula
the bundle $K_{R_m}+D_m+(s+1)f^*A$ has a nonzero section. Outside its
zero set the height is bounded below. Finally
$$
 h_{D_m}(y)\le h(g(y))+O_m(1)\le\log P+O_m(1)
$$
since $g^*H_\infty-D_m$ is effective and all entries in
\eqref{common} are integers with a common leading coordinate one.
Together with \eqref{param} this gives \eqref{canonicalbound}.

\subsection{A congruence class away from the exceptional set}

On the open $U_m$,
the relative small diagonal is smooth of codimension $m-1$.
Blow up its closure in $R_m$ and resolve away from $U_m$, obtaining
$\pi:W_m\to R_m$ with $W_m$ smooth projective. Denote by $E_m$ the
closure of the exceptional divisor over $U_m$. Then
$$
 K_{W_m}\equiv_{\rm lin}\pi^*K_{R_m}+(m-2)E_m+G_m,\quad G_m\ge0 .
$$
Indeed the Jacobian divisor is effective for a birational morphism
between smooth varieties, and its coefficient on the indicated divisor
is given by the smooth blowup formula. The support of $G_m$ lies over
the complement of $U_m$.

The line bundle
$$
 L_m=\pi^*(g^*H_\infty+f^*A)
$$
is big, since the two maps together recover the parameter and every
entry on $U_m$. Apply Theorem~\ref{vojta} with $\eta=1$.
Outside the exceptional set, for a lift $z$ of a tuple $y$ as in
\eqref{canonicalbound} off the diagonal,
\begin{equation}\label{WY}
 \begin{aligned}
 h_{K_{W_m}}(z)&\le(1+C_d)\log P+O_m(1),\\
 h_{K_{W_m}}(z)&\ge (m-2)h_{E_m}(z)
                 -(1+(s+1)C_d)\log P-O_m(1).
 \end{aligned}
\end{equation}
The lower bound requires that $y$ avoid the zero set used in
\eqref{canonicalbound}. Fix $m$ so large that
\begin{equation}\label{choose}
 (m-2)\rho/6>2+(s+2)C_d .
\end{equation}
All varieties, sections and exceptional sets are now fixed.

Project the exceptional set to $R_m$ and include the zero set above and
the diagonal closure. Their union is proper. On our affine chart of
$U_m$ choose a polynomial $\Phi(t,x_1,\ldots,x_m)$ vanishing on this
union and nonzero on $U_m$. Such a polynomial exists by taking the
closure in the chart and clearing denominators. It is nonzero on the
generic fiber, and hence on the fibers of a nonempty open subset of
the base. This also follows by openness of the smooth morphism on the
locus $\Phi\ne0$. By the choice of $T$, all sufficiently late $t_P$
belong to this open subset.

We next choose a prime $p$ between $P^{\rho/6}$ and $2P^{\rho/6}$.
Outside finitely many fixed primes the family on $\cU$ and its
relative diagonal spread out smoothly over the chosen base open, and
the morphism over $U_m$ is the corresponding blowup. Indeed all the
schemes, open conditions and isomorphisms here are given by finite
data. One can construct the blowup of the smooth relative diagonal on
the model and spread out its isomorphism with the prescribed open of
$W_m$, including the identification of the exceptional divisor with
$E_m$ there. The open defined by $J\ne0$ is kept in these models,
so equal affine coordinates over the same reduced parameter give the
same point of the smooth open. Enlarge the fixed exceptional set of primes to include those
needed for \eqref{hit} with $E_m$.

For a given $P$, discard primes for which the parameter is outside
the chosen chart or base open after reduction. For each entry $x$
also discard the primes for which $J(t_P,x)$ vanishes after reduction.
For each $x\in\mathcal A_P\cap\cU_{t_P}$ this excludes only $O_m(1)$
primes in our interval. In fact the denominators of chart coordinates and nonzero numerators
and denominators of the open conditions have logarithmic size
$O_m(\log P)$ by \eqref{param}. We may take the open conditions on
the base to be principal. The number of primes in the interval tends
to infinity. Averaging over them yields one prime at which at least
half the retained entries reduce into the smooth open.
Among these entries at least a constant times
$$
 P^\rho/p^3\gtrsim P^{\rho/2}
$$
lie in one residue class of $\Z^3$ modulo $p$. Denote this set by $S_P$.

For large $P$, $\Phi$ cannot vanish at every tuple of $S_P^m$.
Indeed a polynomial of degree at most $e$ in a block, if nonzero
on $C_P$, has at most $de$ zeros there. Taking $e$ to bound every
block degree of $\Phi$, we have $\#S_P>de$. Fixing all but one
entry and successively allowing each variable to range over the
whole affine curve would force $\Phi$ to vanish on the fiber,
a contradiction. Choose a tuple where it does not vanish.

This tuple is off the diagonal in characteristic zero and reduces
into the relative diagonal in characteristic $p$. Its lift $z$ reduces
into $E_m$ by properness and the blowup description over $U_m$. Thus
$h_{E_m}(z)\ge\log p-O_m(1)$. Substitution into \eqref{WY} gives
$$
 \left((m-2)\rho/6-2-(s+2)C_d\right)\log P\le O_m(1),
$$
contrary to \eqref{choose}. This proves Proposition~\ref{curve}.

\section{The cap estimate}\label{finish}
\subsection{Rational forms and rational centers}

We first prove \eqref{ell}. Absorb the positive scalar in $A$ into the
radius. It suffices to work with a fixed positive definite rational
form $Q$ and radius $S$ equal to a fixed multiple of $R$. When $S<1$
the entire ellipsoid is contained in a ball of bounded radius, so suppose
$S\ge1$. Write $T=S d(c)$ and $s=T^{1/2-\delta}$ with $0<\delta<1/2$.
If $T$ is bounded in terms of $Q,\delta$, the assertion follows from
the same elementary lattice count.

Consider first the integer points in a ball of radius $u\le s$ on this
ellipsoid. Proposition~\ref{capcurve} with $C_0=1$ places them on an
intersection of bounded degree. Translate by one of the integer points,
if there is one. The translated coordinates are integers of maximum norm
at most $2u$. The equation at infinity is still $Q(x)=0$, so no component
has a real point at infinity. Discard components entirely at infinity and
apply Proposition~\ref{curve} with $P=2+2u$ to each remaining irreducible
component. The number of points is at most
\begin{equation}\label{smallcap}
 C_{Q,\delta,\rho}(1+u)^\rho
\end{equation}
for every $\rho>0$. This translation keeps the loss local even when $c$
has very large coordinates.

For $r>s$, the part of the ellipsoid inside $B(w,r)$ is covered by
$O_Q(1+r^2/s^2)$ balls of radius $s$. To see this, fix an invertible
matrix $M$ with $Q(x)=|Mx|^2$. The map $x\mapsto M(x-c)$ takes the
ellipsoid to $S\bS^2$. In its image take a maximal set of points
separated by $\tau=\min(S,s/\|M^{-1}\|)$. The spherical caps of chordal
radius $\tau/2$ centered there have disjoint interiors and area
$\pi\tau^2/4$ each. Their union is contained in the sphere and in
a ball of radius $\|M\|r+\tau/2$. Recentering this ball at any point of
the intersection and doubling its radius bounds the union's area by
$O_Q(\min(S^2,(r+\tau)^2))$. This gives the stated covering number,
since for $\tau=S$ only a bounded number are needed, and the
$\tau$-balls pull back inside balls of radius $s$.

By \eqref{smallcap} and the covering,
$$
 \begin{aligned}
 N_A(c,w;R,r)&\lesssim_{A,\delta,\rho}
 (1+r)^\rho(1+r^2 T^{-1+2\delta})\\
 &\lesssim_{A,\delta,\rho}(1+r)^\rho T^{2\delta}(1+r^2/T).
 \end{aligned}
$$
Since $r>T^{1/2-\delta}$,
$T^{2\delta}\le r^{2\delta/(1/2-\delta)}$.
Choose $\rho=\eps/2$ and $\delta=\min(\eps/16,1/4)$.
Then $2\delta/(1/2-\delta)\le\eps/2$.
The case $r\le s$ follows from \eqref{smallcap} with $u=r$.
Since $T\sim_A R d(c)$, this proves \eqref{ell}.

\subsection{An irrationality dichotomy}

We prove \eqref{irr} using only Proposition~\ref{curve}.
Let $\mathcal M$ be the set counted by $N_A(c,w;R,r)$ and assume it is
nonempty. Choose $m_0\in\mathcal M$, write $\mathcal P=\mathcal M-m_0$
and set $a=c-m_0$. Then
\begin{equation}\label{translated}
 |x|\le 2r,\quad x^{\mathsf T}Ax=2(Aa)\cdot x\quad (x\in\mathcal P).
\end{equation}
Let $F(x)=x^{\mathsf T}Ax-2(Aa)\cdot x$.
The vector space of real polynomials of degree at most two vanishing
on $\mathcal P$ contains $F$ and is the kernel of an integer matrix.
If it were one-dimensional, $F$ would be a real multiple of a polynomial
with rational coefficients. Its quadratic and linear terms would then
give $A=\lambda B$ with $B$ rational and invertible, and $Ba\in\Q^3$.
This would imply $a,c\in\Q^3$, contrary to the alternatives in
part (ii) of Theorem~\ref{real}.

We can therefore choose another polynomial $G$ in the kernel independent
of $F$. The homogenization of $F$ is irreducible over $\C$ since its
quadratic part in $x$ has rank three, whereas a product of two linear
forms has rank at most two. Homogenize $G$ to its own degree, which
is one or two. The two projective surfaces have no common component,
so their intersection has degree at most four. It has no real point at
infinity by positive definiteness. Discard any component contained
in the plane at infinity, since it contributes no affine point.
Proposition~\ref{curve} applied to each remaining component with
$P=2+2r$ gives \eqref{irr}. The constant depends
only on $\eps$ because the degree bound is absolute. This completes
the proof of Theorem~\ref{real} and hence of Theorem~\ref{main}.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}